\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,graphicx,booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Uniform entropy loss and exceptional projections at quartic Salem scales},pdfauthor={Mark Gladden}}
\definecolor{ink}{HTML}{1F466F}
\definecolor{pine}{HTML}{006E69}
\definecolor{rust}{HTML}{A74724}
\newtheorem{main}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[proposition]{Example}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Law}{\operatorname{Law}}
\newcommand{\dd}{\dim_{\mathrm H}}
\newcommand{\ep}{\varepsilon}
\newcommand{\err}{\operatorname{err}}
\newcommand{\osc}{\mathrm e}
\newcommand{\fracpart}[1]{\lVert #1\rVert_{\R/\Z}}
\newcommand{\fwd}{F}
\newcommand{\rev}{R}
\title{Uniform entropy loss and exceptional projections\\at quartic Salem scales}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $\beta$ be a quartic Salem number and fix a finite digit set in $K=\mathbb Q(\beta)$. There exist $m\ge 1$ and $\varepsilon>0$ such that $H(\sum_{j=0}^{m-1}\beta^{-j}X_j)\le (1-\varepsilon)m\log\beta$ for all independent digits on this set. The law may change at every position. The infinite series gives full mass to a Borel set of packing dimension at most $1-\varepsilon$. We extend the reciprocal Fourier construction of Cheng, Fang, Ma and Zhang by controlling two families of Fourier factors at the same sites through successive arithmetic returns. For independent identically distributed digit pairs of finite support in $K^2$, suppose the Shannon entropy rate of the truncated planar sums, with coincidences merged, is at least $\log\beta$. Then the projected measures have Hausdorff dimension below one exactly in the directions in $\mathbb P^1(K)$. We obtain the same exceptional set for a class of series with independent noise whose law varies from site to site.
\end{abstract}

\section{The entropy bound and its geometric consequences}\label{sec:intro}

Can independent digits at a quartic Salem base avoid dimension loss if we change their distribution at every scale? For any fixed finite alphabet in the field of the base, a single finite block already rules this out.

Let $\beta>1$ be a real algebraic integer of degree four with other conjugates $\beta^{-1},\zeta,\bar\zeta$, where $|\zeta|=1$. Write $K=\Q(\beta)\subset\R$. For a finite-valued random variable $Z$ use natural logarithms and put
\[
 H(Z)=-\sum_z \Pr(Z=z)\log\Pr(Z=z),\qquad 0\log 0=0 .
\]
In particular, the probabilities of words giving the same sum are added before the entropy is taken. For a Borel probability $\mu$ we use $\dd\mu=\inf\{\dd E:E\text{ Borel},\ \mu(E)=1\}$.

\begin{main}[Independent schedules]\label{thm:uniform}
For every nonempty finite $D\subset K$ there exist $m\ge1$ and $\ep>0$, depending only on $\beta,D$, such that
\begin{equation}\label{eq:main}
 H\left(\sum_{j=0}^{m-1}\beta^{-j}X_j\right)\le (1-\ep)m\log\beta
\end{equation}
for all independent $D$-valued $X_0,\ldots,X_{m-1}$. For every independent sequence $(X_j)_{j\ge0}$ on $D$, the law of $\sum_{j\ge0}\beta^{-j}X_j$ gives full mass to a Borel set of packing dimension at most $1-\ep$.
\end{main}

A schedule is the list of marginal laws, which may include point masses. The full-measure set may depend on the schedule. Since Hausdorff dimension is bounded by packing dimension, the same gap holds for Hausdorff dimension. The dependence on the alphabet is necessary (Section~\ref{sec:infinite}).

\smallskip
For the projection problem put $\pi_t(x,y)=x+ty$ for $t\in\R$ and $\pi_\infty(x,y)=y$. Write $\pi_t\mu$ for the image measure. These give all orthogonal projections onto lines up to identification and a nonzero scalar. Call $t$ exceptional for $\mu$ when
\[
              \dd\pi_t\mu<\min(1,\dd\mu).
\]
We use the coefficients of the linear form as projective coordinates, with $\PP^1(K)=K\cup\{\infty\}$.

\begin{main}[Exceptional directions]\label{thm:projections}
Let $(U_j,V_j)_{j\ge0}$ be independent identically distributed pairs with any finitely supported law on $K^2$. The two entries of a pair may be dependent. Put
\[
 (X_n,Y_n)=\sum_{j=0}^{n-1}\beta^{-j}(U_j,V_j),\quad
 \mu=\Law\left(\sum_{j=0}^\infty\beta^{-j}(U_j,V_j)\right),\quad
 h=\lim_{n\to\infty}\frac{H(X_n,Y_n)}n .
\]
Then $\dd\mu=h/\log\beta$, and
\begin{align}
 \dd\pi_t\mu&=\min(1,h/\log\beta) &&(t\in\R\setminus K),\label{eq:outside}\\
 \dd\pi_t\mu&<1 &&(t\in\PP^1(K)).\label{eq:inside}
\end{align}
In particular, if $h\ge\log\beta$, the exceptional set is exactly $\PP^1(K)$.
\end{main}

The limit exists by subadditivity, since concatenation gives the sum of two independent shorter sums with a deterministic rescaling of the second. The gap in \eqref{eq:inside} is uniform over the weights for a fixed alphabet and direction. At and above the threshold it cannot be uniform over the directions. We give examples at equality in Section~\ref{sec:examples}.

The iid case of Theorem~\ref{thm:uniform} suffices for \eqref{eq:inside}. The following version uses the freedom to choose a new law at each site.

\begin{main}[Varying noise]\label{thm:noise}
Choose positive integers $r,b$ with $\beta^{r/2}< b<\beta^r$. Let $W_0,W_1,\ldots$ be iid uniform on $\{0,\ldots,b-1\}^2$. Independently of this sequence let $Z_0,Z_1,\ldots$ be independent random vectors with arbitrary laws on a fixed finite subset of $K^2$. For the law $\nu$ of
\begin{equation}\label{eq:noise}
 \sum_{i=0}^\infty\beta^{-ri}W_i+\sum_{j=0}^\infty\beta^{-j}Z_j
\end{equation}
we have $\dd\pi_t\nu=1$ for $t\notin\PP^1(K)$ and $\dd\pi_t\nu<1$ for $t\in\PP^1(K)$. Consequently the exceptional set is again $\PP^1(K)$.
\end{main}

Such integers exist for every sufficiently large $r$. The first series supplies the lower bound outside $K$. Inside $K$ the projected alphabet stays finite even if the noise laws take infinitely many different values. The result concerns measure dimension. It gives neither a classification of projected supports nor absolute continuity at the directions of dimension one.

\subsection{Precedents and the difficulty with changing laws}

Cheng, Fang, Ma and Zhang (CFMZ) proved the strict Hausdorff dimension drop for fair binary digits at every quartic Salem base and obtained explicit deficits at the two bases below two \cite[Theorems~1.1--1.2]{CFMZ}. Their earlier paper \cite[Theorem~1.1]{Corr} treats correlation dimension. OpenAI \cite[section on degree-four Salem parameters]{OASalem} proved singularity in the fair case below two, using reciprocal multipliers, controlled multiples of returns and lower bounds for cosine factors. Both singularity and the correlation dimension bound leave open the possibility of full Hausdorff dimension. We build on the Shannon entropy argument of CFMZ. In particular, the positive trigonometric product, the reciprocal reflection, the delay exponent $3/2$ and the comparison of growth rates $(5/2)^k$ and $2^k$ come from \cite[Lemmas~2.1, 4.1 and Propositions~5.2, 6.3]{CFMZ}. Our additional task is to retain enough frequencies when the zeros of the individual factors vary from site to site.

Other results address distinct aspects of the problem. Feng \cite[Theorems~1.1--1.2]{Feng} studies the multifractal formalism and the range of local dimensions for Salem Bernoulli convolutions. Streck's strict entropy bound for integer digits and an expanding conjugate requires the absence of conjugates on the unit circle \cite[Theorem~1.1]{Streck}. The absolute continuity criterion of CFMZ for biased binary digits \cite[Theorem~A]{Outside} excludes Salem bases. For projections, Algom \cite[Section~1.2 and Question~1]{Algom} discusses the analogous rational exceptional set for fully supported iid grid measures of dimension below one at integer bases. Our formula outside $K$ follows from the line dimension formula, as explained in Section~\ref{sec:projectionproof}. The strict bound inside $K$ is the part requiring an entropy deficit.

Write $\osc(x)=\exp(2\pi i x)$. For binary digits the elementary estimate
\[
 |1-p+p\osc(x)|^2=1-4p(1-p)\sin^2(\pi x)\ \ge\ \cos^2(\pi x)
\]
works independently at every site. Thus the fair Fourier lower bounds already handle changing binary biases after an affine normalization. For the digits $0,1,2$ even positive weights can annihilate the Fourier factor at any prescribed $x\in(1/4,1/2)$. Indeed, with $z=\osc(x)$,
\begin{equation}\label{eq:cancel}
             1-2\cos(2\pi x)z+z^2=0 .
\end{equation}
The three coefficients are positive and can be normalized to sum to one. Figure~\ref{fig:mask} shows the cancellation.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
\begin{scope}[x=1.55cm,y=1.55cm]
\fill[ink!7] (0:1)--(135:1)--(270:1)--cycle;
\draw[gray!70] (0,0) circle[radius=1];
\draw[black!65,->] (-1.18,0)--(1.29,0) node[above] {$\Re$};
\draw[black!65,->] (0,-1.14)--(0,1.2) node[right] {$\Im$};
\draw[ink,thick] (0:1)--(135:1)--(270:1)--cycle;
\foreach \pos in {0,135,270}\fill[ink] (\pos:1) circle (1.7pt);
\node[below right] at (0:1) {$1$};
\node[above left] at (135:1) {$z$};
\node[below right] at (270:1) {$z^2$};
\fill[rust] (0,0) circle (2pt);
\node[rust,above left,inner sep=2pt] at (0,0) {$0$};
\end{scope}
\begin{scope}[shift={(3.7cm,-1.42cm)},x=14cm,y=3cm]
\draw[gray!45] (0,1)--(.5,1);
\draw[black!65,->] (0,0)--(.54,0) node[below] {$u$};
\draw[black!65,->] (0,0)--(0,1.14) node[above right,inner sep=0pt] {Modulus};
\foreach \x/\lab in {0/0,.125/{1/8},.25/{1/4},.375/{3/8},.5/{1/2}}{
  \draw (\x,0)--++(0,-.025) node[below,inner sep=3pt] {$\lab$};
}
\foreach \y/\lab in {.5/{1/2},1/1}{
  \draw (0,\y)--++(-.006,0) node[left] {$\lab$};
}
\draw[pine,dashed,line width=1pt] plot[domain=0:.5,samples=61] (\x,{cos(360*\x/2)});
\draw[ink,line width=1.1pt] plot[domain=0:.5,samples=121] (\x,{abs(sqrt(2)+2*cos(360*\x))/(2+sqrt(2))});
\fill[rust] (.375,0) circle (2pt);
\node[pine] at (.375,.78) {$|\cos(\pi u)|$};
\node[ink,fill=white,inner sep=1pt] at (.15,.22) {$\dfrac{|\sqrt2+2\cos(2\pi u)|}{2+\sqrt2}$};
\end{scope}
\end{tikzpicture}
\caption{Cancellation on three digits. For $z=\osc(3/8)$ the triangle with vertices $1,z,z^2$ contains the origin with weights proportional to $(1,\sqrt2,1)$. On the right the solid curve is the mask modulus for these fixed weights as the frequency $u$ changes. The dashed curve is the minimum over all weights on $0,1$. The ternary zero moves when the middle weight changes according to \eqref{eq:cancel}.}
\label{fig:mask}
\end{figure}

A fixed finite list of possible laws would simplify the problem. At every position one could sample a digit from each law, all independently, and sum them. The resulting iid block sum is the desired sum plus independent noise, so has at least its entropy by conditioning. But the enlarged alphabet, and hence the available deficit, would depend on the list. We allow the full simplex.

We repeat a list of $N$ laws periodically to test Fourier coefficients of the original $N$-term sum. We first choose a multiplier for which both direct and reflected factors stay away from zero at many centers on the cycle. A second moment argument then selects a multiple of each arithmetic return that preserves enough good centers. This can lengthen the delay by a factor of order the reciprocal density. This cost fits within the growth estimates of CFMZ uniformly in the cycle length, allowing us to fix $N$ before the laws are supplied.

\section{A finite Fourier criterion}\label{sec:fourier}

After multiplication by a common positive integer we may suppose $D\subset\Z[\beta]$. The change rescales all sums and preserves their entropies and dimensions. The reciprocal polynomial of $\beta$ gives $\beta^{-1}\in\Z[\beta]$ and an involution $\tau$ of $K$ sending $\beta$ to $\beta^{-1}$. Write $w'$ for the image of $w$ under $\beta\mapsto\zeta$. Then $(\tau w)'=\overline{w'}$, and $\zeta$ is not a root of unity, as its conjugate $\beta$ is greater than one.

If $w\ne0$ is the difference of two $N$-term sums, $|\tau w|\le C\beta^N$ and $|w'|\le C N$. Its integral norm therefore gives
\begin{equation}\label{eq:norm}
 1\le |w|\,|\tau w|\,|w'|^2,\qquad
 |w|\ge c_D\beta^{-N}N^{-2}.
\end{equation}
The last bound, with a changed constant, also holds before clearing denominators. All sums are in one bounded interval. Throughout the proof positive constants denoted by $C$ may change from line to line.

Let $S_N=\sum_{j=0}^{N-1}\beta^{-j}X_j$ and $\widehat\mu_N(\xi)=\E\osc(\xi S_N)$. We use the following finite version of the trigonometric product estimate of \cite[Lemma~2.1]{CFMZ}. It permits arbitrary complex phases and a subset of the frequencies.

\begin{lemma}\label{lem:product}
Fix $0<c_{\min}\le c_{\max}<\infty$ and an integer $s$ with $Q=\beta^s>2$. Suppose $c_{\min}\le c\le c_{\max}$ and $J\subset\{0,\ldots,N-1\}$ has successive gaps at least $s$. If $0<\alpha\le1/2$ and $|\widehat\mu_N(c\beta^n)|\ge\alpha$ for every $n\in J$, then
\begin{equation}\label{eq:entropy}
 H(S_N)\le N\log\beta+2\log N+C-\tfrac12 |J|\alpha^2 ,
\end{equation}
where $C$ depends only on $\beta,D,c_{\min},c_{\max},s$.
\end{lemma}

\begin{proof}
Choose phases $\phi_n$ so that $\E\cos(2\pi c\beta^n S_N+\phi_n)\ge\alpha$, and put
\[
 P(x)=\prod_{n\in J}\big(1+\alpha\cos(2\pi c\beta^n x+\phi_n)\big).
\]
On $[-1,1]$, $\log(1+\alpha t)$ lies above its endpoint chord, which is increasing. Thus every factor contributes to $\E\log P(S_N)$ at least
\[
 \frac{(1+\alpha)\log(1+\alpha)+(1-\alpha)\log(1-\alpha)}{2}
 \ \ge\ \frac{\alpha^2}{2}.
\]
The function on the left vanishes to second order at zero and has second derivative $1/(1-\alpha^2)$.

Take a fixed interval $I$ containing the sums with a unit margin. In the exponential expansion of $P$, group nonconstant terms by their largest active frequency $\xi_j$, ordering the frequencies increasingly from $j=1$. The signed sum in such a term has magnitude at least $\xi_j(Q-2)/(Q-1)$, by summing all smaller frequencies. The total absolute coefficient in this group before collecting terms is $\alpha(1+\alpha)^{j-1}$. Since $\xi_j\ge c_{\min} Q^{j-1}$ and $|\int_I\osc(vx)\,dx|\le1/(\pi |v|)$ for $v\ne0$, geometric summation gives $\int_I P\,dx\le C$.

Also $|(\log P)'|\le C\beta^N$ by summing the frequencies. Around each distinct atom $x$ take a closed interval of radius $c_1\beta^{-N}N^{-2}$, with $c_1>0$ small enough that the intervals are disjoint by \eqref{eq:norm} and lie in $I$. On each of them $P\ge C^{-1}P(x)$. Hence $\sum_xP(x)\le C\beta^N N^2$. Nonnegativity of relative entropy with respect to the probabilities proportional to $P(x)$ gives
\[
 H(S_N)\le\log\sum_xP(x)-\E\log P(S_N),
\]
which proves \eqref{eq:entropy}.
\end{proof}

\subsection{What must be constructed}

For a probability vector $p$ on $D$ and a real vector $f=(f(d))_{d\in D}$ define the mask modulus and its cost by
\[
 M_p(f)=\left|\sum_{d\in D}p(d)\osc(f(d))\right|,
 \qquad V_p(f)=-\log M_p(f),
\]
allowing infinite cost. The modulus is unchanged by replacing $f$ by $-f$. It changes by at most $2\pi u$ if every phase changes by at most $u$ modulo one. If $\max_d\fracpart{f(d)}\le u\le1/10$, taking real parts gives $M_p(f)>1/2$ and $V_p(f)\le C u^2$.

Fix any cycle $\Z/N\Z$ of laws $(p_j)$, writing $p_j$ for their periodic extension. The random variables in $S_N$ have these marginals at $0\le j<N$ and are independent. For $0\le n<N$,
\begin{equation}\label{eq:product}
 -\log|\widehat\mu_N(c\beta^n)|=\sum_{i=n-N+1}^{n} V_{p_{n-i}}\big((c\beta^i d)_{d\in D}\big).
\end{equation}
The index $n$ will be called a center. The periodic extension is only used to test a larger range of $i$ than the one in \eqref{eq:product}.

For integers $a\le b$, set $I=[a,b]\cap\Z$, $\ell=b-a+1$, $u=a+b$. A multiplier $c>0$ in $\Z[\beta]$ will satisfy
\begin{align}
 \tau c&=\sigma\beta^u c,\quad \sigma\in\{1,-1\},\qquad \Delta=|c'|\in(0,1),\label{eq:recip}\\
 \max_{d\in D}\left(c\beta^a(|d|+|\tau d|)+2\Delta |d'|\right)&<1/100 .\label{eq:small}
\end{align}
Call $I$ its core. For every integer $i$ define two phase vectors, both tested at the \emph{same} site $n-i$,
\begin{equation}\label{eq:phases}
  \fwd_i(d)=c\beta^i d,\qquad \rev_i(d)=c\beta^{u-i}\tau d.
\end{equation}
A set $G$ of centers is good with bounds $(\theta,E)$ if, for every $n\in G$ and for $T=\fwd,\rev$ separately,
\begin{equation}\label{eq:good}
 \min_{i\in I} M_{p_{n-i}}(T_i)\ge\theta,\qquad
 \sum_{i\in I}V_{p_{n-i}}(T_i)\le E .
\end{equation}

\begin{proposition}\label{prop:construction}
There are constants $A,C,c_{\min},c_{\max}>0$ depending only on $\beta,D$ with the following property. For any $k\ge0$, any $N\ge1$ and any cycle of $N$ laws there exist a core and a multiplier satisfying \eqref{eq:recip}--\eqref{eq:small}, and a set $G$ satisfying \eqref{eq:good} for some $\theta>0$, such that
\begin{equation}\label{eq:targets}
 c_{\min}\le c\le c_{\max},\qquad
 \log(1/\Delta)\ge A(5/2)^k,\qquad
 E+\log(N/|G|)\le C 2^k .
\end{equation}
\end{proposition}

\begin{proof}[Deduction of \eqref{eq:main} from Proposition~\ref{prop:construction}]
For $i<a$ use $|\fwd_i(d)|=c\beta^a|d|\beta^{i-a}$. For $i>b$ the integral trace of $c\beta^i d$ gives
\[
 \fracpart{\fwd_i(d)}
 \le c\beta^a|\tau d|\beta^{b-i}+2\Delta|d'| .
\]
By \eqref{eq:small} and the quadratic cost estimate the two tails in \eqref{eq:product} cost at most $C(1+N\Delta^2)$ in total. For $n\in G$ the remaining cost is bounded by $E$, even if the core extends beyond the summation range, since all costs are nonnegative.

The constants in Proposition~\ref{prop:construction} are uniform in both the length and the laws. Choose
\begin{equation}\label{eq:length}
                   N=N_k=\left\lceil\exp\big(A(5/2)^k\big)\right\rceil .
\end{equation}
For \emph{every} list of $N$ laws the proposition gives $N\Delta^2\le 2$. Take the most populated residue class of $G$ modulo $s$ on the representatives $0,\ldots,N-1$, with $\beta^s>2$ fixed. This gives $J$ as in Lemma~\ref{lem:product}, with $|J|\ge |G|/s$ and $\alpha=\min(1/2,\exp(-E-C'))$ for a uniform $C'$. Hence
\[
 H(S_N)\le N\log\beta+2\log N+C-N\exp(-C_1 2^k).
\]
The saving exceeds $2\log N+C+1$ for all sufficiently large $k$, since $\log N=A(5/2)^k+O(1)$. Fix one such $k$ with $N\log\beta>1$. Then $m=N$ and $\ep=1/(N\log\beta)$ work in \eqref{eq:main}. Thus a common block length and deficit work even though the chosen frequencies depend on the laws.
\end{proof}

\section{Choosing a multiplier and reflecting the core}\label{sec:mirror}

\subsection{An initial choice that avoids zeros}

We need a bound uniform over the coefficients of a power sum. Evertse, Schlickewei and Schmidt \cite[Theorem~1.2, (1.18)]{ESS} bound the total number of zeros of a nondegenerate simple recurrence of order $d\ge3$ in terms of $d$ alone. The following elementary estimate suffices.

\begin{lemma}\label{lem:zeros}
Let $z_1,\ldots,z_d$ be unit complex numbers with $z_i/z_j$ of infinite order whenever $i\ne j$. For any nonzero coefficient vector the number of integers $1\le t\le T$ with $\sum_i a_i z_i^t=0$ is at most $C_d T^{1-\gamma_d}$, where $\gamma_d=2^{1-d}$. For fixed $z_1,\ldots,z_d,T$ there exists $\eta>0$ such that the same bound holds for $|\sum_i a_i z_i^t|<\eta$ simultaneously for all probability vectors $a$.
\end{lemma}

\begin{proof}
Delete zero coefficients, taking $C_d$ nondecreasing in $d$. With one term there are no zeros. If $t,t+h$ are zeros and $h>0$, subtraction gives
\[
               \sum_{i<d}a_i(z_i^h-z_d^h)z_i^t=0.
\]
All coefficients here are nonzero. For fixed $h$ apply the induction hypothesis, then sum over $h<T$. If there are $Z$ zeros, this bounds $\binom Z2$ by $C_{d-1}T^{2-\gamma_{d-1}}$, giving the desired exponent. For the second assertion, otherwise take probability vectors with too many small values at thresholds tending to zero. Pass to a fixed offending subset of times and a convergent subsequence of vectors. The limit has too many exact zeros.
\end{proof}

Choose $h_0\ge1$ so that
\[
             w=\beta^{h_0}+\beta^{-h_0}>1,\qquad 0<|w'|<1 .
\]
This is possible by density of the powers of $\zeta$ on the circle. We have $\tau w=w$. If $v\ne0$ belongs to $(D-D)\cup\tau(D-D)$, then
\begin{equation}\label{eq:irr}
      w^M\beta^i v\notin\Q\qquad\text{for every } i\in\Z
\end{equation}
for all sufficiently large $M$. Indeed, two different exceptional exponents would give a rational ratio $w^a\beta^b$ with $a\ne0$. Applying $\tau$ forces $b=0$, and comparing the absolute values at the real and complex embeddings then gives a contradiction. There are only finitely many differences to consider.

Choose $C_0$ with $C_0\log\beta>\log w+\tfrac12\log(1/|w'|)$. For a large integer $M$ take
\[
 B=\lceil C_0M\rceil,\quad I=[-B,B]\cap\Z,\quad
 T=\lfloor |w'|^{-M/2}\rfloor,\quad c=t w^M\quad(1\le t\le T).
\]
For all these candidates \eqref{eq:recip} holds with $\sigma=1$, and both $Tw^M\beta^{-B}$ and $T|w'|^M$ tend to zero. Fix $M$ large enough for \eqref{eq:irr}, \eqref{eq:small}, $\Delta<1$ and
\begin{equation}\label{eq:union}
           2(2B+1)C_{|D|}T^{-\gamma_{|D|}}<1/2 .
\end{equation}
For each of the $2(2B+1)$ phase vectors in \eqref{eq:phases} take the exponentials at $t=1$. Within each vector, distinct entries have ratio of infinite order by \eqref{eq:irr}. The exponentials at other $t$ are their $t$-th powers. Take $\eta$ to be the minimum of $1/2$ and the finitely many positive thresholds from Lemma~\ref{lem:zeros}. We only need this threshold after $M$ has been fixed.

At each center $n$, the union bound \eqref{eq:union} shows that at least half the choices of $t$ pass \emph{all} mask tests with modulus at least $\eta$, even though the test at $i$ uses its own vector $p_{n-i}$. Averaging over the cycle, some single $t$ works at a set $G_*$ of density at least $\rho_*=1/2$. Use this initial multiplier and core, with
\begin{equation}\label{eq:seed}
    \theta_*=\eta,\qquad \ell_*=2B+1,\qquad E_*=\ell_*\log(1/\eta).
\end{equation}
The finite list of possible multipliers and all three bounds in \eqref{eq:seed} are independent of the cycle.

\subsection{The two orientations}

The next step adapts the reciprocal mirror of \cite[Lemma~4.1]{CFMZ}. In a constant schedule one can often reindex a reflected product. Here a reindexing would change the weights, so the two orientations in \eqref{eq:phases} must be carried together.

\begin{lemma}\label{lem:mirror}
Suppose \eqref{eq:recip}--\eqref{eq:good} hold with $0<\theta\le1/2$. Given an integer $L>2\ell$, put
\begin{align*}
 c_+&=(1-\beta^{-L})c,& I_+&=[a,b+L]\cap\Z,\\
 \Delta_+&=\Delta |1-\zeta^L|,& G_+&=G\cap(G+L).
\end{align*}
The addition of centers is modulo $N$. Assume $\Delta_+\le\Delta$. With a constant $C$ depending only on $\beta,D$ and the initial list, set
\[
                  r_L=C(\Delta_++\beta^{-(L-\ell)}).
\]
If $r_L\le\theta/2$, the new data have sign $-\sigma$ and satisfy \eqref{eq:recip}--\eqref{eq:good} with
\begin{equation}\label{eq:propagation}
 \theta_+=\theta-r_L,\qquad E_+=2E+4\ell r_L/\theta+C(1+L\Delta^2).
\end{equation}
\end{lemma}

\begin{proof}
The identity $\tau c_+=-\sigma\beta^{u+L}c_+$ follows by multiplication. Also $|c_+'|=\Delta_+>0$ and \eqref{eq:small} persists since $a$ is unchanged and $c,\Delta$ do not increase. Write $\fwd_i^+,\rev_i^+$ for the new phase vectors. Taking the trace of $c_+\beta^i d$ gives
\begin{equation}\label{eq:trace}
 \fwd_i^+(d)\equiv\sigma\rev_i^+(d)
      -2\Re(c_+'\zeta^i d')\pmod 1 .
\end{equation}
For $j\in I$ compare $\fwd_j^+$ directly with $\fwd_j$, and $\rev_{L+j}^+$ directly with $\rev_j$. Both phase errors are bounded by
\[
    c\beta^{b-L}\max_{d\in D}(|d|+|\tau d|)
    =c\beta^a\beta^{-(L-\ell+1)}\max_{d\in D}(|d|+|\tau d|).
\]
Equation~\eqref{eq:trace} now compares each of the two remaining vectors with the indicated old vector up to a common sign and an extra error at most $2\Delta_+\max_d|d'|$. Thus the four comparisons in Figure~\ref{fig:cores} cost at most $r_L$ each in modulus, with the same constant at every step. For $n\in G_+$ the first core uses $n\in G$ and the second $n-L\in G$, since $p_{n-(L+j)}=p_{(n-L)-j}$. Every old modulus $m_0\ge\theta$ gives a new one at least $m_0(1-r_L/\theta)$. The increase in cost per factor is at most $2r_L/\theta$. For each orientation the two cores therefore cost at most $2E+4\ell r_L/\theta$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
\draw[fill=ink!8,draw=ink] (0,0) rectangle (4,.71);
\draw[fill=gray!7,draw=gray] (4,0) rectangle (9,.71);
\draw[fill=pine!8,draw=pine] (9,0) rectangle (13,.71);
\foreach \x/\lbl in {0/a,4/b,9/{a+L},13/{b+L}}
  \node[above,inner sep=4pt] at (\x,.72) {$\lbl$};
\node at (6.5,.36) {$g=L-\ell$ sites};
\node[ink] at (2,.36) {old $\fwd_j$ at center $n$};
\node[pine] at (11,.36) {old $\rev_j$ at center $n-L$};
\node at (2,1.55) {site $n-j$};
\node at (11,1.55) {site $n-L-j$};
\draw[ink,thick,->] (1.9,-.06)--(1.05,-.95);
\draw[ink,thick,dashed,->] (2.1,-.06)--(3.03,-.95);
\draw[pine,thick,dashed,->] (10.9,-.06)--(9.97,-.95);
\draw[pine,thick,->] (11.1,-.06)--(11.95,-.95);
\node[ink] at (.85,-1.29) {$\fwd_j^+\approx \fwd_j$};
\node[ink] at (3.43,-1.29) {$\rev_j^+\approx\sigma\fwd_j$};
\node[pine] at (9.28,-1.29) {$\fwd_{L+j}^+\approx\sigma\rev_j$};
\node[pine] at (12.18,-1.29) {$\rev_{L+j}^+\approx\rev_j$};
\end{tikzpicture}
\caption{The two copies of the core at a new center $n$, with $j\in[a,b]$. All phase comparisons are coordinatewise modulo one. Solid arrows give direct comparisons. Dashed arrows use \eqref{eq:trace}, with $\sigma$ the old sign. On the right the old center is $n-L$, so each comparison uses the same law on both sides.}
\label{fig:cores}
\end{figure}

For the gap write $g=L-\ell$, $i=b+j$ with $1\le j\le g$. In $c_+\beta^i d=c\beta^i d-c\beta^{i-L}d$ use the \emph{old} trace on the first term. This gives
\begin{equation}\label{eq:gap}
 \fracpart{\fwd_i^+(d)}\le
 c\beta^a\big(|\tau d|\beta^{-j}+|d|\beta^{-(g+1-j)}\big)+2\Delta |d'|.
\end{equation}
For $\rev_i^+$ replace $j$ by $g+1-j$ and $d$ by $\tau d$ in the calculation, using $|(\tau d)'|=|d'|$. By \eqref{eq:small} these bounds are below $1/100$. The mask moduli exceed $1/2$, and summing the squared bounds gives cost at most $C(1+L\Delta^2)$, by the two geometric series and $g\le L$. This proves \eqref{eq:propagation}.
\end{proof}

\section{Arithmetic returns with many good centers}\label{sec:returns}

For a shift $L$ we need both a small value of $|1-\zeta^L|$ and many centers in $G\cap(G+L)$. An elementary recurrence estimate allows us to impose the second requirement after finding an arithmetic return.

\begin{lemma}\label{lem:density}
Let $G$ have density at least $\rho>0$ in $\Z/N\Z$. For every integer $v\ge1$ some $L=t v$ with $1\le t\le B=\lceil4/\rho\rceil$ satisfies
\[
                   |G\cap(G+L)|/N\ \ge\ \rho^2/2 .
\]
\end{lemma}

\begin{proof}
Under the uniform law on the cycle the sum of the indicators of $G+jv$, $1\le j\le B$, has mean $Bp$ with $p=|G|/N$. Its second moment is at least $B^2p^2$. Removing the diagonal leaves at least $B^2p^2-Bp\ge3B^2p^2/4$ for the sum of the ordered off-diagonal intersections in density. Some pair suffices, by translation. This argument allows repeated translates.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:construction}]
Put $\err(q)=|1-\zeta^q|$, and let $q(R)$ minimize it over the positive integers $q\le R$. The pigeonhole principle on the arguments of $1,\zeta,\ldots,\zeta^R$ gives
\[
 \err(q(R))\le 2\pi/R,\qquad q(R)\longrightarrow\infty,\qquad
 \err(tq)\le t\err(q)\quad(t\in\Z_{\ge1}).
\]
The convergence follows because every fixed positive $q$ has nonzero error. A better error than the minimum at $R$ requires an index greater than $R$.

\smallskip
\noindent\emph{Preparation.}
Use the initial data \eqref{eq:seed}. Let $B_0=\lceil4/\rho_*\rceil$, $M_0=1$, $A_0=M_0B_0$ and $q_0=q(R_0)$ for a cutoff $R_0$ to be chosen large. Apply Lemma~\ref{lem:density} with $v=q_0$. The resulting $L_0=t_0 q_0$, $t_0\le B_0$, gives the first reflection and density at least $\rho_0=\rho_*^2/2$. Uniformly over the initial candidates and the choices of $t_0$, for large $R_0$ we have
\begin{equation}\label{eq:preparation}
 \Delta_0\le 2\pi B_0\Delta_*/R_0,\quad
 q_0\le\ell_0=\ell_*+L_0\le2A_0q_0,\quad
 \ell_0\Delta_0\le 4\pi B_0^2 .
\end{equation}
In particular $L_0>2\ell_*$, $\Delta_0\le\Delta_*$ and $r_{L_0}\le\eta/4$ for a sufficiently large cutoff. Lemma~\ref{lem:mirror} gives $\theta_0\ge3\eta/4$. The initial cost $E_0$ may grow with $R_0$. We will choose $R_0$ without using a bound on $E_0$.

\smallskip
\noindent\emph{Subsequent returns.}
For $k\ge1$ fix the deterministic bounds
\begin{equation}\label{eq:multipliers}
 \rho_k=\rho_{k-1}^2/2,\quad B_k=\lceil4/\rho_{k-1}\rceil,\quad
 M_k=4A_{k-1},\quad A_k=M_kB_k .
\end{equation}
Thus $\log(1/\rho_k)=O(2^k)$ and $\log A_k=O(2^k)$ by summing $\log(4B_j)$. With $\delta=\Delta_{k-1}$, set
\begin{equation}\label{eq:cutoffs}
 R_k=\left\lfloor\frac{\delta^{-3/2}}{A_k}\right\rfloor,\qquad
 q_k=q(R_k),\qquad L_k=t_kM_kq_k ,
\end{equation}
where Lemma~\ref{lem:density} for $v=M_kq_k$ chooses $1\le t_k\le B_k$. This guarantees the density $\rho_k$. The choice of the power $3/2$ follows \cite[Proposition~5.2]{CFMZ}. Here the additional multipliers $B_k$ must be allowed for at \emph{every} step.

First consider any sequence $1\le t_j\le B_j$, ignoring the good sets. We will verify the reflection bounds uniformly over such sequences. On entering step $k$ we require
\begin{equation}\label{eq:tests}
 \delta^{-3/2}/A_k\ge2,\qquad
 4\pi A_k^2\delta^{1/2}<1,\qquad
 4\pi A_k A_{k-1}\delta^{1/2}<1 .
\end{equation}
They follow from $x_{k-1}=\log(1/\delta)\ge C_2 2^k$ for a fixed sufficiently large $C_2$. Under \eqref{eq:tests}, rounding down loses at most a factor two, and hence
\begin{align}
 L_k&\le\delta^{-3/2},\qquad \err(q_k)\le4\pi A_k\delta^{3/2},\label{eq:return}\\
 0<\Delta_k&=\delta\err(L_k)\le4\pi A_k^2\delta^{5/2}<\delta^2,\qquad
 x_k\ge(5/2)x_{k-1}-C_3 2^k .\label{eq:amplitude}
\end{align}
Here $C_2,C_3$ depend on \eqref{eq:multipliers} alone. Choose a lower bound $X$ on $x_0$ so large that
\[
 C_3\sum_{j\ge1}(4/5)^j\le X/2,\qquad
 (X/2)(5/2)^{k-1}\ge C_2 2^k\quad(k\ge1).
\]
Such a bound is available by \eqref{eq:preparation}. Inductively, division of \eqref{eq:amplitude} by $(5/2)^k$ and summation give $x_k\ge (X/2)(5/2)^k$, justifying \eqref{eq:tests} at the next step.

\smallskip
\noindent\emph{Separation and error accumulation.}
The preceding reflection, including the preparatory one, gives $\delta\le A_{k-1}\err(q_{k-1})$, since the incoming amplitude was at most one. By \eqref{eq:tests} and \eqref{eq:return} we have
\[
 \err(q_k)<\delta/A_{k-1}\le\err(q_{k-1}).
\]
Consequently $q_k>R_{k-1}\ge q_{k-1}$. Starting with \eqref{eq:preparation} we obtain inductively
\[
 L_k\ge 4A_{k-1}q_k>2\ell_{k-1},\qquad
 \ell_k=\ell_{k-1}+L_k\le2A_k q_k,\qquad
 \ell_k\le2\delta^{-3/2}\le2/\Delta_k.
\]
No lower estimate for the quality of an irrational rotation's returns enters here.

By \eqref{eq:preparation} and the last length bound, $\ell_{k-1}\le C/\delta$ with $C$ independent of $R_0$. Thus the error in Lemma~\ref{lem:mirror} satisfies
\begin{equation}\label{eq:summable}
 \ell_{k-1} r_{L_k}\le C\big(\delta+\ell_{k-1}\beta^{-\ell_{k-1}}\big).
\end{equation}
The sum of the right-hand sides over $k\ge1$ tends uniformly to zero as $R_0$ grows. Indeed $\Delta_j\le\Delta_0^{2^j}$, $\ell_j\ge3^j q_0$, and $y\beta^{-y}\le C\beta^{-y/2}$ for $y\ge1$. Fix $R_0$ large enough for the previous requirements and for this sum to be at most $\eta/4$. It follows by induction that every reflection is admissible, with $r_{L_k}\le\theta_{k-1}/2$ and $\theta_k\ge\eta/2$.

Finally $L_k\delta^2\le\delta^{1/2}$, so \eqref{eq:propagation} and \eqref{eq:summable} give $E_k\le2E_{k-1}+C$. With $R_0$ now fixed the preparatory cost has a finite upper bound over the finite list of initial choices and $t_0$. Thus $E_k\le C'2^k$ uniformly over all cycles. The real multipliers are bounded above by the largest initial candidate and bounded below by a positive constant. Indeed the delays $L_j$ are strictly increasing positive integers, so the product of $1-\beta^{-L_j}$ is at least $\prod_{l\ge1}(1-\beta^{-l})>0$. These facts and the density estimates prove \eqref{eq:targets} with $A=X/2$.
\end{proof}

The single conjugate pair on the unit circle matters in \eqref{eq:return}. For $d$ pairs a simultaneous Dirichlet estimate at cutoff $R$ gives an error of order $R^{-1/d}$. With $R$ of order $\delta^{-a}$ the same bound for the gap cost asks for $a\le2$, whereas a growth factor strictly above two from this estimate asks for $1+a/d>2$. These conditions are incompatible for $d\ge2$. This describes the limitation of the estimate used here.

\section{From a finite block to a full-measure set}\label{sec:infinite}

\begin{proof}[Proof of the dimension assertion of Theorem~\ref{thm:uniform}]
We adapt the iid cover of \cite[Lemma~2.3]{CFMZ}. Take $m,\ep$ from \eqref{eq:main} and form the independent block sums
\[
             Y_j=\sum_{i=0}^{m-1}\beta^{-i}X_{jm+i},\qquad j\ge0,
\]
with laws $q_j$. The independent variables $I_j=-\log q_j(Y_j)$ have expectations at most $(1-\ep)m\log\beta$. Their second moments are uniformly bounded by $|D|^m\sup_{0<x\le1}x\log^2 x$. Thus Kolmogorov's strong law applies to $I_j-\E I_j$, since $\sum_j\operatorname{Var}(I_j)/(j+1)^2<\infty$.

For $\gamma>0$ put $a_\gamma=(1-\ep)m\log\beta+\gamma$. Almost surely for all sufficiently large $l$ the realized $l$-tuple of block sums has probability at least $\exp(-la_\gamma)$. There are at most $\exp(la_\gamma)$ such tuples, and each specifies the series up to a tail of absolute value at most $C\beta^{-ml}$. Let $F_l$ be the union of the corresponding closed intervals of radius $C\beta^{-ml}$. Then $\bigcup_{j\ge1}\bigcap_{l\ge j} F_l$ has full measure. Each intersection has upper box dimension at most $a_\gamma/(m\log\beta)$, since the covering scales decrease by a fixed factor. Countable stability of packing dimension and its upper bound by upper box dimension give the same packing bound for the union. Intersecting these full-measure sets along $\gamma\downarrow0$ proves the assertion.
\end{proof}

For independent series with digit sets $D_i\subset K$ and coefficients $a_i\in K$ the combined alphabet is the finite sumset $\sum_i a_iD_i$. Translations and a common nonzero real rescaling preserve the conclusion. At stride $r$ insert $r-1$ deterministic zeros and use $D\cup\{0\}$. Even the finite-block bound at base $\beta^r$ follows by applying \eqref{eq:main} to $r$ consecutive blocks of $m$ padded positions and using subadditivity.

Three limitations are useful. First, for $U$ uniform on $[0,1)$ and $Tx=\beta x-\lfloor\beta x\rfloor$, setting $X_0=0$ and $X_j=\lfloor\beta T^{j-1}U\rfloor$ for $j\ge1$ gives the series $U$ itself. Thus dependence across sites can destroy the bound. Second, when $\beta<2$ the support for fair digits $0,1$ is the interval $[0,\beta/(\beta-1)]$, since the two images under $x\mapsto x/\beta$ and $x\mapsto1+x/\beta$ cover it. Every full-measure subset is dense there and has upper box dimension one. Third, uniform digits $0,\ldots,\lfloor\beta^r\rfloor-1$ at stride $r$ have separated coding and dimension $\log\lfloor\beta^r\rfloor/(r\log\beta)$, tending to one. Indeed $\beta^r$ is irrational, since its image under $\tau$ differs from it, and the tail after the first differing digit is strictly smaller than one unit at that digit. The dimension follows from equal cylinder masses and separation, or from Lemma~\ref{lem:grid} below. Padding shows that the alphabet dependence in Theorem~\ref{thm:uniform} is essential.

\section{Exact projections}\label{sec:projectionproof}

We first identify the dimension against which the projections are measured. We use the grid formula of Feng and Hu.

\begin{lemma}\label{lem:grid}
Suppose $D_0\subset K^d$ is finite, $W_j$ are iid on $D_0$, and $Z_n=\sum_{j=0}^{n-1}\beta^{-j}W_j$. Then
\[
        \dd\Law\left(\sum_{j\ge0}\beta^{-j}W_j\right)
              =\lim_{n\to\infty}\frac{H(Z_n)}{n\log\beta}.
\]
\end{lemma}

\begin{proof}
Write $Z$ for the infinite sum. The similarities $x\mapsto\beta^{-1}x+w$ for $w\in D_0$ have a common nonsingular linear part and preserve a large compact ball. The Bernoulli coding law is ergodic. By \cite[Theorem~2.3(i)]{FH} the projection entropy of this coding is $\lim_n H(\lfloor\beta^n Z\rfloor)/n$, with floors coordinatewise. By \cite[Theorem~2.8]{FH} the measure is exact dimensional with dimension this entropy divided by $\log\beta$. This is also its full-measure Hausdorff dimension.

Given $Z_n$, the bounded rescaled tail leaves $O(1)$ choices for $\lfloor\beta^n Z\rfloor$. Conversely, each grid index restricts every coordinate of $Z_n$ to an interval of length $O(\beta^{-n})$. By \eqref{eq:norm} there are $O(n^2)$ possible values in each coordinate. The chain rule therefore bounds the difference of the two entropies by $O(\log(n+1))$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:projections}]
Lemma~\ref{lem:grid} gives the joint dimension. For $t\in K$ the scalar digits $U_j+tV_j$ lie in a fixed finite subset of $K$, as do $V_j$ in the vertical case. Theorem~\ref{thm:uniform} gives \eqref{eq:inside}.

For $t\in\R\setminus K$ the form $(x,y)\mapsto x+ty$ is injective on $K^2$. Hence
\begin{equation}\label{eq:injection}
                 H(X_n+tY_n)=H(X_n,Y_n)\qquad(n\ge1).
\end{equation}
The projected maps are $x\mapsto\beta^{-1}x+u+tv$. Drop null letters and merge equal translations by adding their weights. One map gives a point mass. Otherwise we have iid choices from finitely many distinct contracting similarities with positive weights. At length $n$ every map has slope $\beta^{-n}$, so the entropy of the random composed map is exactly the left-hand side of \eqref{eq:injection}, including any exact overlaps already present in the plane. Its Lyapunov exponent in absolute value is $\log\beta$. The entropy-rate dimension formula of OpenAI \cite[main theorem]{OALine} and Kittle and Kogler \cite[Theorem~1.1]{KK} now gives \eqref{eq:outside}. Exact dimensionality \cite[Theorem~2.8]{FH} identifies the positive-mass and full-mass definitions of dimension here.

Alternatively, two distinct translations with this common slope preclude a common fixed point, giving affine irreducibility. The subspaces $\{0\}$ and $\R$ give the two terms $h/\log\beta$ and $1$ in Hu's minimum \cite[Theorem~1.2]{Hu}. Appendix~\ref{sec:hochman} gives a proof of \eqref{eq:outside} using only the older result of Hochman. When $h\ge\log\beta$, equations \eqref{eq:outside} and \eqref{eq:inside} give the stated exceptional set.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:noise}]
The images $\beta^r,\beta^{-r},\zeta^r,\bar\zeta^r$ are distinct since $\zeta$ has infinite order. Hence $\beta^r$ is quartic Salem with $\Q(\beta^r)=K$. For the first series in \eqref{eq:noise} the first differing digit in a coordinate cannot be cancelled by its tail since $(b-1)/(\beta^r-1)<1$. Thus the entropy rate per occupied site is $2\log b>r\log\beta$. Theorem~\ref{thm:projections} at base $\beta^r$ gives dimension one outside $K$.

If $A,B$ are independent and $\Pr(A+B\in E)=1$ for a Borel set $E$, then $\Pr(A\in E-b)=1$ for almost every $b$ under the law of $B$. Thus $\dd\Law(A+B)\ge\dd\Law(A)$. Apply this to the two projected series. In a direction in $\PP^1(K)$, instead combine the digits at the original sites, padding the first series by zeros. The projected digits are independent on a fixed finite subset of $K$, so Theorem~\ref{thm:uniform} applies. One projection of dimension one implies $\dd\nu\ge1$ by Lipschitz monotonicity, giving the claimed benchmark.
\end{proof}

Independence of the added process from the first series is relevant. Taking its negative on the occupied sites would cancel the entire first series. Theorem~\ref{thm:noise} does not give a formula outside $K$ for a general changing sequence of laws.

\section{The threshold and the size of the gap}\label{sec:examples}

\subsection{Products and the critical law}

If the two digit coordinates in Theorem~\ref{thm:projections} are independent and the marginal measures have dimensions $d_1,d_2$, Lemma~\ref{lem:grid} gives $h=(d_1+d_2)\log\beta$. Thus the dimension outside $K$ is $\min(1,d_1+d_2)$.

\begin{example}[Above the threshold at every quartic base]\label{ex:threshold}
For $1<\beta<2$ take independent fair binary digits in each coordinate. By \cite[Proposition~3.1 and Lemma~3.2]{CFMZ} the two possible bases are the roots greater than one of
\[
       x^4-x^3-x^2-x+1,\qquad x^4-2x^3+x^2-2x+1 .
\]
At $\sqrt2$ these polynomials take the respective values $3-3\sqrt2$ and $7-6\sqrt2$, and at $2$ the values $3$ and $1$. Thus $\beta^2>2$. Conditional on the odd positions the even digits are recoverable from the sum by first-difference separation. Each marginal entropy at level $n$ is at least $\lceil n/2\rceil\log 2$. Consequently $h\ge\log 2>\log\beta$. Even if all odd positions are given arbitrary independent binary biases, independently of the even digits, Theorem~\ref{thm:noise} applies with $r=b=2$ and zero noise at the even positions.

For $\beta>2$ use $b=\lfloor\beta\rfloor$ uniform digits in each coordinate. Then $b<\beta<b^2$, so separation gives $h=2\log b>\log\beta$. In both ranges one obtains an example with $h>\log\beta$ on a finite integer alphabet.
\end{example}

Equality $h=\log\beta$ is attainable on the same alphabet. For any two joint digit laws $p,q$, couple one digit $W_p,W_q$ with these marginals and take iid copies of the coupling. Adding the sequence of differences to one sequence gives the other, so
\[
             |h(p)-h(q)|\le H(W_p-W_q).
\]
For nearby laws, matching the common masses makes the mismatch probability tend to zero, so the right side tends to zero on this fixed finite alphabet. Interpolate from a point mass to the law of Example~\ref{ex:threshold} and use continuity. Below the threshold all projected dimensions are below one. Some can equal the joint dimension. For instance, take $Y=0$ and $X$ a nonconstant binary iid series on $\{0,1\}$. The even-position argument gives positive rate, and Theorem~\ref{thm:uniform} gives strict loss. Every finite projection preserves the joint dimension.

\begin{corollary}[More coordinates]\label{cor:product}
Let $X_1,\ldots,X_d$, $d\ge2$, be mutually independent series, each with iid digits in a finite subset of $K$ and common base $\beta$. Write $s_i=\dd\Law(X_i)$. The projective coefficient vectors $[a_1:\cdots:a_d]$ for which $\sum_i a_iX_i$ has dimension below one form exactly $\PP^{d-1}(K)$ if and only if $s_i+s_j\ge1$ for all $i\ne j$.
\end{corollary}
\begin{proof}
In a field direction divide by a common scalar and apply Theorem~\ref{thm:uniform}. Outside the field choose two nonzero entries with ratio outside $K$. Their sum with the indicated coefficients has dimension $\min(1,s_i+s_j)$ by the two-coordinate formula. Adding the other independent terms preserves the lower bound. Conversely, a pair with sum of dimensions below one gives a direction outside the field supported on that pair with dimension below one.
\end{proof}

\subsection{No uniform gap in the field directions}

If $h\ge\log\beta$, then for each $t_0\in\R\setminus K$,
\begin{equation}\label{eq:limit}
                       \lim_{t\to t_0}\dd\pi_t\mu=1 .
\end{equation}
In particular, the dimensions approach one along field directions, since $\Q\subset K$ is dense. This is a special case of lower semicontinuity for a fixed shift-invariant source \cite[Theorem~5.3, (40)]{Losonczi}. Indeed on a compact neighborhood of $t_0$ the similarities preserve a common compact interval, have derivative $\beta^{-1}$ bounded strictly between zero and one, and depend continuously on $t$ in $C^1$. The source is a fixed Bernoulli measure on the pair alphabet.

Here is a direct argument. Put $Z_n(t)=X_n+tY_n$, $Q_n(t)=\lfloor\beta^n Z_n(t)\rfloor$, and $h_t=\lim_n H(Z_n(t))/n$. Write $S=Z_n(t)+\beta^{-n}W$, with $W$ independent and distributed as a finite future sum starting at unit scale. Given $S$, the uniform bound on $|W|$ allows only boundedly many values of $Q_n(t)$. Thus, uniformly for $t$ in the neighborhood,
\[
 H(S)\ge H(Q_n(t))+H(S\mid Q_n(t))-C
       \ge H(Q_n(t))+H(W)-C ,
\]
where the last step conditions further on $Z_n(t)$. Iterating over blocks gives $h_t\ge(H(Q_n(t))-C)/n$. For $|t-t_0|\le\beta^{-n}$, coupling by the same digits gives $|Q_n(t)-Q_n(t_0)|\le C'$ since $Y_n$ is bounded, so the entropies differ by $O(1)$. The grid formula of \cite[Theorems~2.3(i), 2.8]{FH} gives $H(Q_n(t_0))/n\to\log\beta$ by \eqref{eq:outside} and bounded tails, which affect the grid entropy by $O(1)$. Taking $n$ large and then $t$ close gives $\liminf_{t\to t_0}h_t\ge\log\beta$. For $t\in K$ use Lemma~\ref{lem:grid} and for $t\notin K$ use \eqref{eq:outside}. This gives \eqref{eq:limit}.

\appendix
\section{A proof outside the field using Hochman's theorem}\label{sec:hochman}

We adapt the consecutive-approximation argument of Solomyak and Shmerkin in \cite[proof of Theorem~1.6]{Hochman}, separating distinct atoms after all coincidences have been merged.

Fix $t\in\R\setminus K$ and clear one common denominator from both coordinates. Suppose that for every sufficiently large $n$ there are two distinct joint atoms whose difference $(A_n,B_n)$ satisfies
\[
                       |A_n+t B_n|<\beta^{-3n}.
\]
Then $B_n\ne0$ for large $n$ by \eqref{eq:norm}. Since the real coordinates are bounded,
\[
 D_n=A_n B_{n+1}-A_{n+1}B_n
     =(A_n+tB_n)B_{n+1}-(A_{n+1}+tB_{n+1})B_n=O(\beta^{-3n}).
\]
The algebraic integer $D_n$ has $|\tau D_n|=O(\beta^{2n})$ and $|D_n'|=O(n^2)$. If nonzero, $|D_n|\ge c\beta^{-2n}n^{-4}$ by its norm, impossible for large $n$. Thus the ratios $-A_n/B_n$ are eventually constant in $K$. By \eqref{eq:norm} they differ from $t$ by $O(\beta^{-2n}n^2)$, a contradiction. Restoring the scale, we have infinitely many levels with spacing at least $c\beta^{-3n}$ between distinct projected atoms.

Use bits for dyadic entropies and put $n'=n\log_2\beta$. At those levels the dyadic partition of resolution $\lfloor4n'\rfloor$ separates the atoms for large $n$. By \eqref{eq:injection} the partition entropy for the discrete approximation is $H(X_n,Y_n)/\log 2$. If $d=\dd\pi_t\mu<1$, Hochman's theorem for equal contraction ratios \cite[Theorem~1.3, (5)--(6)]{Hochman} says that the entropy increment from resolution $\lfloor n'\rfloor$ to $\lfloor4n'\rfloor$ is $o(n)$. The coarse entropy is $d n'+o(n)$ by the limit preceding that theorem. Translating the attractor to contain zero preserves each level's spacing and discrete entropy. Dividing along the separated subsequence gives $d=h/\log\beta$. Finally $d\le\min(1,h/\log\beta)$ by the joint dimension in Lemma~\ref{lem:grid} and Lipschitz monotonicity. This settles $d=1$ as well.

\section*{Contributions}
Mark Gladden directed the research at EQP AI and takes responsibility for the manuscript. Generative AI developed and critiqued the mathematical arguments, compared the literature and prepared the text and figures. No human or formal verification of these written proofs is claimed.

\small
\setlength{\bibsep}{3pt}
\raggedright
\bibliographystyle{plainnat}
\bibliography{references}
\end{document}